\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\per}{per}
\newcommand{\E}{\mathbb E}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title{\Large The Berkowitz--Devlin conjecture on large permanents}
\author{Kenny Daniel\\\small\texttt{platypii@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
\noindent
Let $d=\sum_i(1-\max_j\abs{a_{ij}})$ for a complex contraction $A$.
We prove the Berkowitz--Devlin conjecture with $\abs{\per A}\le e^{-d/5}$.
When $\abs{\per A}$ is bounded away from zero, this improves
$d=O(\sqrt n)$ to $d=O(1)$. Sampling columns at random reduces the proof
to a moment estimate for a shifted sum of independent biased signs.
For the free boson quenches of Kagamihara et al., the second R\'enyi
entropy divided by twice the particle number is at least one fifth of
the mean row deficit.
\end{abstract}

\setlength{\parindent}{0pt}
\setlength{\parskip}{5pt plus 1pt minus 1pt}

A permutation matrix has permanent one. If $\abs{\per A}$ is large
for a contraction $A$, how many rows can lack an entry of modulus close to one?

Let $A=(a_{ij})$ be a complex $n\times n$ matrix with $\norm A_{2\to2}\le1$.
Write $m_i=\max_j\abs{a_{ij}}$ and $d=\sum_i(1-m_i)$.
Berkowitz and Devlin \cite[Theorem~2(ii)]{BD} proved
$\abs{\per A}\le 2\exp(-cd^2/n)$ for an absolute $c>0$.
Their Conjecture~1 asks for $\abs{\per A}\le f(n)e^{-Cd}$ with $C>0$
and $f$ polynomial. The prefactor disappears on taking direct sums.
For $k$ copies the conjecture gives $\abs{\per A}^k\le f(kn)e^{-Ckd}$,
and $f(kn)^{1/k}\to1$.

\begin{theorem}\label{main}
Every complex contraction $A$ satisfies
\[
  \abs{\per A}\le \exp\!\left(-\frac15\sum_i(1-m_i)\right).
\]
\end{theorem}

If $\abs{\per A}\ge1/2$, then $d\le5\log 2<3.5$. Hence at most 34 rows
have $m_i\le0.9$. The remaining rows attain their maxima in distinct columns, since
each column has squared norm at most one.

For $0\le A\le I$, Kripner et al.\ \cite[Theorem~1.3]{Kri}
proved $\per A\le e^{-\operatorname{tr}(I-A)/68}$, where $\operatorname{tr}(I-A)\ge d$.
For unitary $A$, Ercan's inequality \cite[Theorem~2]{Ercan} applied to $A/\sqrt2$
gives $\abs{\per A}\le1$. Theorem~\ref{main} quantifies the loss when $d>0$.

For the $4\times4$ all-ones matrix $J$, the orthogonal reflection $I-J/2$
has $d=2$. Grouping permutations by the number of points moved gives
$\per(I-J/2)=(1+6-8+9)/16=1/2$. Thus any universal $C$ must satisfy
$1/2\le e^{-2C}$, or $C\le(\log 2)/2\approx0.3466$.

\textit{Proof idea.}
Taking absolute values term by term loses cancellation. For the unitary
Fourier matrix this gives $n!\,n^{-n/2}$, which grows without bound.
We sample columns independently with probability $p$. To preserve
cancellation, we sum over bijections from the sampled columns to each
fixed row set before taking the squared modulus.

We track the expected logarithm of a weighted sum of these squares.
The endpoints $p=0,1$ isolate the empty minor and the full permanent.
In the derivative, Xu's cancellation identity \cite[Lemma~2.1(a)]{Xu}
reduces the effect of the random column choices to one sum per row.
We choose row weights to control the second moments, giving $C=1/6$.
The fourth and sixth moments quantify the slack in Cauchy--Schwarz
and raise $C$ to $1/5$.\footnote{The Lean file
\texttt{Minors.lean} proves Theorem~\ref{main}, Lemma~\ref{signs} and
the reflection bound. It computes the moments by adding one sign at a time.}

\newpage
\begin{proof}
Assume $\per A\ne0$. Include each column independently with probability
$p$ in a set $S$. For a row set $T$, the permanent $\per A[T,S]$ sums products
over bijections from $S$ to $T$. It is zero for unequal sizes and one
when both sets are empty.

Give row $i$ a smooth weight $R_i(p)>0$ with $R_i(0)=R_i(1)$.
Set $\varepsilon_i(T)=1$ if row $i$ is free ($i\notin T$) and $-1$ otherwise.
In the orthonormal basis $(e_T)$ indexed by row sets, define
\[
 v_S(T)=\per A[T,S]\prod_i R_i^{\varepsilon_i(T)/4},\qquad
 H_S=\norm{v_S}^2,\qquad F(p)=\E_p\log H_S.
\]
Expanding $\per A$ along $S$ shows that some $\per A[T,S]$ is nonzero,
so $H_S>0$. Only the empty row set contributes at $p=0$ and only the full
set at $p=1$. Thus
\begin{equation}\label{endpoints}
 F(1)-F(0)=2\log\abs{\per A}-\sum_i\log R_i(0).
\end{equation}

\textit{Differentiating.}
For fixed $S$ put $u=v_S/\norm{v_S}$. Define the ratio for adding
column $j$ and the mean sign of row $i$ under the law $\Pr(T)=\abs{u(T)}^2$ by
\[
 r_j=\frac{H_{S\cup\{j\}}}{H_{S\setminus\{j\}}},\qquad
 z_i=\sum_T\varepsilon_i(T)\abs{u(T)}^2.
\]
Fix the weights and all column choices except $j$. The conditional mean of
$\log H_S$ has slope $\log r_j$ in the inclusion probability of $j$.
At fixed $S$, differentiating the weights contributes $z_i R_i'/(2R_i)$ per row.
Thus
\begin{equation}\label{derivative}
 F'(p)=\E_p\left[\sum_j\log r_j+\sum_i\frac{R_i'}{2R_i}z_i\right].
\end{equation}
Since $\log r_j\le r_j-1$, it suffices to bound $\sum_j r_j$.

\textit{Adding a column.}
Let $U_i e_T=e_{T\cup\{i\}}$ if $i$ is free and zero otherwise.
Using row $i$ changes its weight from $R_i^{1/4}$ to $R_i^{-1/4}$.
Expanding along column $j$ therefore gives
\[
 v_{S\cup\{j\}}=C_jv_{S\setminus\{j\}},\qquad
 C_j=\sum_i\frac{a_{ij}}{\sqrt{R_i}}U_i.
\]
If $j\notin S$, then $r_j=\norm{C_j u}^2$. For $j\in S$ we use the adjoint to keep the same $u$.
\[
 H_S=\abs{\langle C_j^*v_S,v_{S\setminus\{j\}}\rangle}
 \le \norm{C_j^*v_S}\sqrt{H_{S\setminus\{j\}}},
 \qquad\text{so}\qquad r_j\le\norm{C_j^*u}^2.
\]
To sum both bounds over \emph{all} columns, write the indicator
$X_j=\mathbf1_{\{j\in S\}}$ as $p+(X_j-p)$. Then
\begin{equation}\label{center}
 r_j\le (1-p)\norm{C_ju}^2+p\norm{C_j^*u}^2
       -(X_j-p)\big(\norm{C_ju}^2-\norm{C_j^*u}^2\big).
\end{equation}

\textit{Summing over columns.}
Under $\Pr(T)=\abs{u(T)}^2$, row $i$ is free with probability
$\norm{U_i u}^2=(1+z_i)/2$ and used with probability $\norm{U_i^*u}^2=(1-z_i)/2$.
Applying the contractions $A^\top$ and $A^*$ to
$(U_i u/\sqrt{R_i})_i$ and $(U_i^*u/\sqrt{R_i})_i$ coordinatewise gives
\[
 \sum_j\norm{C_ju}^2\le\sum_i\frac{1+z_i}{2R_i},\qquad
 \sum_j\norm{C_j^*u}^2\le\sum_i\frac{1-z_i}{2R_i}.
\]
The last term of \eqref{center} need not average to zero since $u$ depends on $X_j$.
But the cross terms cancel by $U_i^*U_k=U_kU_i^*$ for $i\ne k$. The diagonal operator
$U_i^*U_i-U_iU_i^*$ multiplies $e_T$ by $\varepsilon_i(T)$. Thus
\[
 \norm{C_ju}^2-\norm{C_j^*u}^2
 =\langle u,(C_j^*C_j-C_jC_j^*)u\rangle
 =\sum_i\frac{\abs{a_{ij}}^2}{R_i}z_i.
\]

\newpage
\textit{Reducing to one row.}
Put $B_i=\sum_j\abs{a_{ij}}^2(X_j-p)$. The last term in \eqref{center}
sums to $-\sum_i B_i z_i/R_i$. Substituting the bounds into \eqref{derivative}
and using $\log r_j\le r_j-1$ gives
\[
 F'(p)\le\sum_i\left(\frac{1+\E_p[(1-2p+R_i'-2B_i)z_i]}{2R_i}-1\right).
\]
Since $\abs{z_i}\le1$, integration and \eqref{endpoints} bound
$-2\log\abs{\per A}$ from below by the sum over rows of
\begin{equation}\label{row}
 -\log R_i(0)+\int_0^1
 \left(1-\frac{1+\E_p\abs{1-2p+R_i'-2B_i}}{2R_i}\right)dp .
\end{equation}
Our target for row $i$ is $2(1-m_i)/5$.

\textit{Choosing the weights.}
Write $m=m_i>0$, $\delta=1-m$, $q=p(1-p)$ and $b_j=\abs{a_{ij}}^2/m$.
The row norm bound and independence give
\[
 0\le b_j\le m,\qquad
 \sum_j b_j^2\le\sum_j\abs{a_{ij}}^2\le1,\qquad
 \E_p B_i=0,\quad \E_p B_i^2=m^2q\sum_j b_j^2\le m^2q.
\]
To bound the expectation in \eqref{row} by $m$, choose
$R_i'=-\delta(1-2p)$. This scales the mean to $m(1-2p)$ while leaving
the variance unchanged. Taking $x=1/5+q$ and $R_i=1-\delta x$ gives
\[
 1-2p+R_i'-2B_i=mY,\qquad
 Y=1-2p-2\sum_j b_j(X_j-p).
\]
Since $\E_pY^2\le(1-2p)^2+4q=1$, Cauchy--Schwarz gives
$\E_p\abs Y\le1$. Write $L(p)=1-\E_p\abs Y$ for the slack.
With $f(t)=(1-\delta t)^{-1}$ we have $-\log R_i(0)=\delta\int_0^{1/5}f(t)\,dt$
and $2R_i-1-m=2\delta(1/2-x)$. Hence \eqref{row} equals
\begin{equation}\label{gain}
 \delta\left[\int_0^{1/5}f(t)\,dt+\int_0^1(1/2-x)f(x)\,dp\right]
 +\frac m2\int_0^1 L(p)f(x)\,dp.
\end{equation}

\textit{From $1/6$ to $1/5$.}
Since $1/5\le x\le9/20$, both integrals in brackets have nonnegative
weights. Their total mass and first moment are
\[
 \frac15+\int_0^1(1/2-x)\,dp=\frac13,\qquad
 \int_0^{1/5}t\,dt+\int_0^1(1/2-x)x\,dp=\frac{19}{300}.
\]
Using only $f\ge1$ and $L\ge0$ gives at least $\delta/3$ per row, hence $C=1/6$.

For $C=1/5$ we sharpen both estimates. The weighted mean of the arguments
of $f$ is $a=19/100$. By convexity the bracket is at least $f(a)/3$.
The shift $1/5$ ensures $x\ge a$, so $f(x)\ge f(a)$ in the last integral too.

If $b_j=1$ for some $j$, then $Y=1-2X_j$ and $L(p)=0$.
When $m<1$, the following lemma bounds the average slack away from zero.

\begin{lemma}\label{signs}
Let $0\le b_j\le m\le1$ with $\sum_j b_j^2\le1$. For independent
Bernoulli$(p)$ variables $X_j$, the variable $Y=1-2p-2\sum_j b_j(X_j-p)$
satisfies $\int_0^1(1-\E_p\abs Y)\,dp\ge\frac{2}{25}(1-m^2)$.
\end{lemma}

Since $1-m^2=\delta(1+m)$, the contribution \eqref{gain} is at least
\[
 f(a)\left(\frac{\delta}3+\frac m2\int_0^1 L(p)\,dp\right)
 \ge\frac{\delta}{1-19\delta/100}\left(\frac13+\frac{m(1+m)}{25}\right)
 \ge\frac{2\delta}{5}.
\]
The last inequality follows from $30m^2-27m+7>0$. Summing over the rows
proves Theorem~\ref{main}.
\end{proof}

\newpage
\setlength{\parskip}{3pt plus 1pt minus 2pt}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}
\begin{proof}[Proof of Lemma~\ref{signs}]
If $m=0$ the integral is $1/2$. Otherwise add independent terms
$-2b_j(X_j-p)$ with $0\le b_j\le m$ until $\sum_j b_j^2=1$.
By conditional Jensen this can only increase $\E_p\abs Y$.

Write $\langle W\rangle=\int_0^1\E_p W\,dp$. Now $\E_p Y^2=1$, so
$2(1-\langle\abs Y\rangle)=\langle(\abs Y-1)^2\rangle$.
Multiply $(1+x)^2(10-x^2)\le54$ for $x\ge0$ (maximum at $2$)
by $(x-1)^2$ and average at $x=\abs Y$ to get
\[
 108(1-\langle\abs Y\rangle)
 \ge\langle(Y^2-1)^2(10-Y^2)\rangle
 =12(\langle Y^4\rangle-1)-(\langle Y^6\rangle-1).
\]

For $0<p<1$ write $u=1-2p=\tanh s$. Each sign $\xi_j=1-2X_j$ has
$\E_p e^{t\xi_j}=\cosh(s+t)/\cosh s$, so its cumulants
$c_k=(d/ds)^k\log\cosh s$ satisfy $c_1=u$ and $c_{k+1}=(1-u^2)c_k'(u)$.
By independence, $Y=u+\sum_j b_j(\xi_j-u)$ has cumulants $\kappa_1=u$ and
$\kappa_k=P_k c_k$ for $k\ge2$, where $P_k=\sum_j b_j^k$.

The moments $M_n=\E_pY^n$ satisfy $M_0=1$ and
$M_{n+1}=\sum_{j=0}^n\binom nj\kappa_{j+1}M_{n-j}$
\cite[\S\S 2.3--2.5]{McC}. With $\kappa_2=1-u^2$ this gives
\[
 M_6=15-30u^4+16u^6+20u(3-2u^2)\kappa_3
     +15\kappa_4+10\kappa_3^2+6u\kappa_5+\kappa_6.
\]
Since $u$ is uniform on $[-1,1]$, averaging with $\langle u^{2j}\rangle=1/(2j+1)$ gives
\begin{align*}
 \langle Y^4\rangle-1&=\tfrac8{15}(3-2P_3-P_4),\\
 \langle Y^6\rangle-1&=\tfrac8{21}(27-30P_3-21P_4+8P_3^2+12P_5+4P_6),\\
 108(1-\langle\abs Y\rangle)&\ge
 \tfrac8{105}(117-18P_3+21P_4-40P_3^2-60P_5-20P_6).
\end{align*}
By $P_3^2\le P_2P_4=P_4$ and $P_k\le m^{k-2}$ for $k\ge2$, the expression in parentheses is at least
\[
 117-18m-19m^2-60m^3-20m^4
 =(1-m)(117+99m+80m^2+20m^3)\ge114(1-m^2),
\]
since $3-15m+80m^2>0$. Now $8\cdot114/(105\cdot108)>2/25$, as required.
\end{proof}

\textbf{Free boson quenches.}
For Mott insulator and charge density wave quenches, Kagamihara et al.\
\cite[eqs.~(17)--(20)]{Kag} express the second R\'enyi entropy $S_2$
via the single-particle overlap matrix $Z$ as
\[
 e^{-S_2}=\per A_Z,\qquad
 A_Z=\begin{pmatrix}I-Z&Z\\ Z&I-Z\end{pmatrix},\qquad 0\le Z\le I.
\]
On $(v,v)$ and $(v,-v)$, $A_Z$ acts by $I$ and $I-2Z$, so it is a contraction.
For $N$ particles let $g$ be the mean of its $2N$ row maxima in modulus.
Since $d=2N(1-g)$, Theorem~\ref{main} gives $S_2/(2N)\ge(1-g)/5$,
the linear improvement over $10^{-5}(1-g)^2$ anticipated in
\cite[eqs.~(37)--(38)]{Kag}.

In the two-site Mott quench with hopping $h$ at $ht=\pi/4$, the first-site
amplitudes are $(1,i)/\sqrt2$. Rephasing gives $Z_{ij}=1/2$ for all $i,j$.
Conjugating $A_Z$ by $\operatorname{diag}(I,-I)$ gives the reflection
$I-J/2$, so even here the coefficient is at most $(\log 2)/2$.

\textbf{Acknowledgment.} OpenAI Codex assisted with the research, proofs and writing.

\small
\setlength{\parskip}{0pt}

\end{document}